\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,xcolor,fancyhdr}
\usepackage[margin=1.04in,headheight=15pt,headsep=16pt,footskip=30pt]{geometry}
\definecolor{ink}{HTML}{182E43}
\definecolor{teal}{HTML}{10635E}
\definecolor{slate}{HTML}{455C6D}
\usepackage[colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal]{hyperref}
\hypersetup{pdftitle={Strict entropy concavity for Bernoulli sums with Fibonacci weights and longer recurrences},
pdfauthor={Joshua Wicoff},pdfsubject={Shannon entropy of weighted Bernoulli sums},
pdfkeywords={entropy concavity, Fibonacci weights, Bernoulli sums, mutual information}}
\fancypagestyle{first}{\fancyhead{}}

\newcommand{\sect}[2]{\par\addvspace{9pt}{\raggedright\large\bfseries\color{ink}#1\quad #2\par}\nobreak}
\newcommand{\lead}[1]{\textbf{\color{ink}#1.}\enspace}
\newcommand{\fin}{\unskip\nobreak\hfill\(\square\)}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\sech}{sech}
\newcommand{\cost}{\mathcal K}
\newcommand{\ee}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\begin{document}
\thispagestyle{first}
\begingroup\centering
{\LARGE\bfseries\color{ink} Strict entropy concavity for Bernoulli sums\\[3pt] with Fibonacci weights and longer recurrences\par}
\vspace{4pt}
{\large Joshua Wicoff\par}
{\small Independent Researcher\quad$\cdot$\quad
\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}\quad$\cdot$\quad\href{https://joshuawicoff.com/contact/}{Contact}\par}
\endgroup
\begingroup\small
\lead{Abstract}For independent Bernoulli variables of common parameter $p$ with weights $1,2,3,5,8,\ldots$, we prove that the Shannon entropy $H_n$ of every finite prefix sum satisfies $-p(1-p)H_n''(p)\ge n/200$ in nats. This settles the Fibonacci case of Neunh\"auserer's entropy concavity conjecture. We also obtain a bound of $3n/100$ for a separate family in which each recurrence sums at least three consecutive predecessors. Both results allow steps exceeding the total of all previous weights. The proof expands the entropy lost to coincident sums into a finite sum of mutual information terms and bounds their second derivatives.
\par\endgroup
\sect{1}{Two families of weights}
Let $X_1,\ldots,X_n$ be independent Bernoulli$(p)$ variables. For fixed positive integer weights define
\[
 S_i=\sum_{j=1}^i w_jX_j,\qquad H_i(p)=H(S_i),\qquad
 h(p)=-p\log p-(1-p)\log(1-p).
\]
All logarithms are natural, $0\log 0=0$ and $H_0=0$. Write $P_i=\sum_{j=1}^i w_j$, with $P_i=0$ for $i\le0$. Start with $w_1=1$. A \emph{separating step} has $w_i>P_{i-1}$. A \emph{sum step} has $w_i=w_{i-1}+\cdots+w_{i-m}$ for $2\le m\le i-1$.

\lead{Theorem}For each $i\ge2$ take either a separating step or a sum step. Choose one rule for the entire sequence of sum steps.
\[
\begin{array}{lll}
 \text{\rm A.}&m=2 & \gamma=1/200,\\
 \text{\rm B.}&m\ge3\ \text{\rm (possibly varying with the step)} & \gamma=3/100.
\end{array}
\]
For every $1\le i\le n$ and $0<p<1$,
\begin{equation}\label{th}
 -p(1-p)(H_i-H_{i-1})''\ge \gamma,\qquad -p(1-p)H_n''\ge \gamma n .
\end{equation}
Consequently $H_n-n\gamma h$ is concave on $[0,1]$, and $H_n$ is strictly concave there with unique maximum at $1/2$.

\lead{The Fibonacci question}Neunh\"auserer's recursive law \cite[\S\S1,3]{N} has lengths $a_i=1+P_i$. At each step the right copy shifts by $w_i=a_i-a_{i-1}$, with $a_0=1$. Taking $X_i=1$ for the left choice, the one-based position is $a_i-S_i$, of entropy $H_i$. The example $a_1=2$, $a_{i+1}=a_i+a_{i-1}+1$ singled out in \cite{MO} gives lengths $2,4,7,12,20,\ldots$ and weights $1,2,3,5,8,\ldots$ by subtraction. Rule A therefore proves Conjecture 3.1 for this example at every finite length.

We do not settle arbitrary increasing lengths or arbitrary mixtures of A and B. The weighted formulation also appears in Amir's answer to \cite{MO}. The Shepp--Olkin theorem \cite{HJ} treats unweighted sums with varying parameters. Here all bits have the same parameter and distinct subsets may have the same weight.

\newpage
\sect{2}{A recursion that keeps every representation}
Put $q=1-p$, $u=pq$ and $C_i=H(X_i\mid S_i)$. Given $X_i$, the new sum is a translate of the old one. The chain rule gives
\begin{equation}\label{loss}
 H_i-H_{i-1}=h-C_i .
\end{equation}
We will bound $\cost C_i$, where $\cost f=-uf''$ and $\cost h=1$. With $p$ varying in $(0,1)$, the support of each finite law is fixed and the positive masses are polynomials, so all these derivatives exist.

For example, at weights $1,2,3$ the only ambiguous sum is $3$. Its two representations have masses $pq^2$ and $qp^2$, so $C_3=u h$. At later steps an ambiguous sum may already have several representations on each side.

\lead{Two masses per residue}For now arbitrary sum steps of length $m\ge2$ are allowed. The weights strictly increase and $w_i>P_{i-2}$. Indeed, at a sum step $w_i\ge w_{i-1}+w_{i-2}>P_{i-3}+w_{i-2}$ by induction. Thus $P_{i-1}<2w_i$. Write $F_j$ for the mass function of $S_j$, with $S_0=0$. For $0\le s<w_i$ put $f=F_{i-1}(s)$ and $g=F_{i-1}(s+w_i)$. These are all possible old masses in this residue. The new sum $s+w_i$ has competing masses $pf,qg$.

For any degree-one homogeneous function $\Phi$ on nonnegative pairs, zero at the origin, put
\[
 \Delta_\Phi(f,g)=\Phi(f,g)-f\Phi(1,0)-g\Phi(0,1),\qquad
 D_i[\Phi]=\sum_{s=0}^{w_i-1}\Delta_\Phi(f,g).
\]
Define $J(x,y)=(x+y)\log(x+y)-x\log x-y\log y$. Since $J$ vanishes on both axes, summing the conditional entropies gives $C_i=D_i[J\circ\diag(p,q)]$. Matrices act on column vectors. At a separating step $D_i[\Phi]=0$ for every $\Phi$.

\lead{One sum step}Let $k=i-m$ and $L=m-1$. If both masses are positive then $s\le P_{i-1}-w_i=P_{k-1}<w_{k+1}$. Every representation of $s$ omits the weights from $k+1$ through $i-1$. Every representation of $s+w_i$ includes them all, since even omitting $w_{k+1}$ leaves total weight below $w_i$. Removing these bits leaves the pair $F_k(s),F_k(s+w_k)$ with factors $q^L,p^L$. Conversely every such positive pair extends by these forced bits.

For $0\le t<w_k$, now let $f=F_{k-1}(t)$ and $g=F_{k-1}(t+w_k)$. The three masses of $S_k$ at $t,t+w_k,t+2w_k$ are $qf,pf+qg,pg$. Pairing consecutive entries and applying the factors gives the two images of $(f,g)^{\mathsf T}$ under
\[
 T_0=\diag(q^L,p^L)\begin{pmatrix}q&0\\p&q\end{pmatrix},\qquad
 T_1=\diag(q^L,p^L)\begin{pmatrix}p&q\\0&p\end{pmatrix}.
\]
Both starts are below $w_i$ since $w_i>2w_k$. No other start contributes. Axis pairs have zero gap. For each $T$, $\Delta_\Phi(T(f,g)^{\mathsf T})$ equals $\Delta_{\Phi\circ T}(f,g)$ plus $f,g$ times the respective gaps of its columns. The column $(q^m,p^m)^{\mathsf T}$ occurs first in $T_0$ and second in $T_1$. The other columns lie on axes. As $\sum_t(f+g)=1$, this proves
\begin{equation}\label{rec}
 D_i[\Phi]=\Delta_\Phi(q^m,p^m)+D_k[\Phi\circ T_0]+D_k[\Phi\circ T_1].
\end{equation}

\newpage
\sect{3}{From the recursion to a positive integral}
Starting at $i$, descend from each sum step to its index $k=i-m$ as in \eqref{rec}, stopping at a separating step. Write $m_1,m_2,\ldots$ for the successive lengths encountered. These depend only on the weights. At each existing depth $d$ let
\[
 L_j=m_j-1,\qquad R_j=\sum_{\ell=1}^j L_\ell,\qquad R=R_d,\qquad D=1+d+R .
\]
For each word $\ee=(\ee_1,\ldots,\ee_{d-1})$ of zeros and ones form
\begin{equation}\label{A}
 A=\diag(p,q)\,T_{\ee_1}^{(1)}\cdots T_{\ee_{d-1}}^{(d-1)}
                  \diag(q^{m_d},p^{m_d})=\begin{pmatrix}a&b\\c&e\end{pmatrix},
\end{equation}
where superscript $j$ uses $L_j$. Define $I(A)=J(a+b,c+e)-J(a,c)-J(b,e)$. This is the total mass times the mutual information of row and column after normalization. The first gap on the right of \eqref{rec}, after the preceding compositions, is precisely $I(A)$. Iteration yields the finite identity
\begin{equation}\label{depth}
 C_i=\sum_{d\ge1}E_d,\qquad E_d=\sum_{\ee\in\{0,1\}^{d-1}} I(A),
\end{equation}
with $E_d=0$ at absent depths. There is one empty word at depth one.

\lead{Exponents and determinant}Let $K=1+\sum_j\ee_j$, $W=p^{K-1}q^{d-K}$ and $s=p/q$. Any nonzero product in a matrix entry has states $y_0,\ldots,y_{d-1}$ in $\{0,1\}$, from row to column. It is $p^\alpha q^{D-\alpha}$ with
\begin{equation}\label{exp}
 \alpha=K+\sum_{j=1}^d L_j y_{j-1}.
\end{equation}
Indeed the first factor gives $1-y_0$, each transition gives $L_jy_{j-1}+\ee_j+y_{j-1}-y_j$, and the last factor gives $(L_d+1)y_{d-1}$. The differences telescope. By triangularity the product of the two constant paths is the determinant $\delta=ae-bc>0$. Hence
\begin{equation}\label{det}
 \sqrt\delta=Wu^{1+R/2},\qquad \sum_{\ee}W=1.
\end{equation}
A single switch at $j<d$ is possible from $1$ to $0$ for symbol $0$, and from $0$ to $1$ for symbol $1$. Dividing by $\sqrt\delta$, these paths contribute $s^{R_j-R/2}$ and $s^{R/2-R_j}$, respectively, to the corresponding off-diagonal entries.

\lead{A positive kernel}Splitting at $t=1$ gives $J(x,y)=\int_0^\infty\min(1,1/t)\,xy/(x+ty)\dd t$ for $x,y>0$, also valid on the axes by continuity. Set $U=a+tc$, $V=b+te$. After subtraction the numerator over $UV(U+V)$ is $t\delta^2$, so
\begin{equation}\label{kernel}
 I(A)=\int_0^\infty\min(t,1) B(t)\dd t,\qquad B(t)=\frac{\delta^2}{UV(U+V)}.
\end{equation}

\newpage
\sect{4}{A derivative bound for each matrix}
\lead{Lemma 1}At any depth $d\ge2$, for any fixed $0\le r\le L_1$,
\begin{equation}\label{der}
 \cost I(A)\le\frac{D+(R-r)^2+2(R-r-L_d)^2+2r^2}{4u}\,I(A).
\end{equation}
Here and below the operator acts on the full dependence on $p$.

\lead{Proof}We first show $B(1)\le I(A)/2$. Divide each of $U,V,U+V$ by its value at $1$ and write the result as $1-\lambda+\lambda t$, with $\lambda\in[0,1]$ specific to each factor. Invert $t$ in the upper half of \eqref{kernel}. On $(0,1)$ the two integrands for $I(A)/B(1)$ now have the common numerator $t$. The second set of denominators replaces each $\lambda$ by $1-\lambda$. Each pair of corresponding factors has sum $1+t$, so its product is at most $(1+t)^2/4$. The sum of the two integrands is at least twice their geometric mean. Thus
\[
 \frac{I(A)}{B(1)}\ge\int_0^1 \frac{16t}{(1+t)^3}\dd t=2 .
\]

Set $\theta=\log(p/q)$ and substitute $t=x\exp(-r\theta)$ in \eqref{kernel}. Including the Jacobian, write
\[
 Y(x,\theta)=e^{-r\theta}\min(xe^{-r\theta},1)\,B(xe^{-r\theta}),\qquad
 I(A)=\int_0^\infty Y(x,\theta)\dd x .
\]
 For fixed $x>0$, on either side of $x_0=\exp(r\theta)$, it is $q^D$ times an exponential of an affine function of $\theta$ divided by three positive sums of exponentials. Indeed $\delta^2$ is a single monomial of degree $4D$, while each denominator contributes $q^D$ after writing $p=q\exp\theta$. In \eqref{exp} a path starting in row $1$ loses $r$ in its exponent. Thus the total range of exponents in $U+V$ after factoring out $q^D$ has length at most $R-r$. For $U$ and $V$ separately the final state is fixed, reducing each bound to $R-r-L_d$.

The second logarithmic derivative of a sum of positive exponentials in $\theta$ is the variance of the exponents under their normalized weights. On an interval of length $\ell$ this is at most $\ell^2/4$ by comparison with its midpoint. Let $Z=\partial_\theta\log Y$ and $v=q-p$. Since $\partial_\theta p=u$ and $-\partial_\theta^2\log(q^D)=Du$,
\[
 \cost Y=\frac{Y}{u}\bigl(-\partial_\theta^2\log Y-Z^2+vZ\bigr)
 \le\frac{Y}{4u}\bigl(D+(R-r)^2+2(R-r-L_d)^2\bigr).
\]
We used $-Z^2+vZ\le v^2/4$ and $4Du+v^2\le D$.

\lead{Moving boundary}At $x_0$ the two formulas for $Y$ agree. The left $\theta$ derivative minus the right one is $-rY(x_0)$ from the factor $\min(t,1)$. Multiplying by $x_0'=rx_0$ adds $-r^2B(1)$ to $\partial_\theta^2 I$. The resulting extra cost is $r^2 B(1)/u\le r^2I/(2u)$, giving \eqref{der}.

For each fixed matrix word and compact interior bias interval, $a,e$ are bounded below by positive constants. The bounds $U\ge a$, $V\ge te$, $U+V\ge a+te$ and $t\asymp x$ give $Y=O(1)$ near zero and $Y=O(x^{-2})$ at infinity. Its first two log derivatives are bounded on each side, so these bounds also dominate the ordinary derivatives used above.\fin

\newpage
\sect{5}{Controlling the size of the information terms}
Define the decreasing function
\[
 G(z)=\int_0^1\int_0^1\frac{\dd x\dd y}{z+x+y},\qquad z\ge0 .
\]
\lead{Lemma 2}For a nonnegative matrix as in \eqref{A} with $\delta>0$ and total mass $T=a+b+c+e$,
\begin{equation}\label{size}
 I(A)\le\sqrt\delta\,G\left(\frac{b+c}{\sqrt\delta}\right).
 \qquad\text{If }bc>0,\qquad I(A)\le\frac{\delta^2}{2Tbc}.
\end{equation}
\lead{Proof}Hold the row and column masses fixed by subtracting $y/T$ from each diagonal entry and adding $y/T$ to each off-diagonal entry for $0\le y\le\delta$. The new determinant is $\delta-y$. The diagonal entries stay nonnegative since $\delta\le ae$. At $y=\delta$ the rows and columns are independent, with zero information. Differentiation of the four cell terms and integration back to $y=0$ give
\begin{equation}\label{margin}
 I(A)=\frac1T\int_0^\delta\log\left(1+
 \frac{\delta-y}{bc+(b+c)y/T+y^2/T^2}\right)\dd y .
\end{equation}
Possible logarithmic singularities at zero are integrable. The second bound follows from $\log(1+x)\le x$.

Dropping $bc$ in \eqref{margin} bounds the right side above by the information of a triangular matrix with off-diagonal sum $z=b+c$, diagonal sum $a+e$ and diagonal product $\delta$. Such diagonal entries $A_1,A_2$ exist since $(a+e)^2\ge4\delta$. For this triangular matrix the information is the mixed difference of $t\log t$ at $z$ with increments $A_1,A_2$, hence equals
\begin{equation}\label{rect}
 \int_0^{A_1}\int_0^{A_2}\frac{\dd y\dd x}{z+x+y}.
\end{equation}
For fixed $A_1 A_2$ its derivative with respect to $\log A_1$ is
\[
 A_1A_2\int_0^1
 \left(\frac{1}{z+A_1+t A_2}-\frac{1}{z+A_2+t A_1}\right)\dd t .
\]
This is nonpositive for $A_1\ge A_2$. Thus equality of the two sides maximizes the integral. Scaling both by $\sqrt\delta$ gives the first bound.\fin

\lead{Constants}We will use
\begin{equation}\label{G}
 G(0)=2\log 2<7/5,\quad G(1)\le 8/15,\quad G(2)\le7/20,\quad
 G(kx)\le G(k)/x\quad(0<x\le1,\ k\ge0).
\end{equation}
The last inequality holds pointwise in the integral. For the middle two, let $Z$ be the sum of two independent uniform $[0,1]$ variables minus one. Then $|Z|\le1$, $\mathbb E Z^2=1/6$ and $Z$ is symmetric. For $t=k+1>1$,
\[
 G(k)=\mathbb E\frac{t}{t^2-Z^2}\le \frac1t+\frac{1}{6t(t^2-1)} .
\]
Finally $\log 2<7/10$ follows by summing the first four terms of $\exp(7/10)$.

\newpage
\sect{6}{Rule A: contraction when each sum uses two weights}
Fix $i$. A separating step has $C_i=0$, so suppose it is a sum step. At every depth of its descent $R=d$ and $D=2d+1$. We first bound the sizes $E_d$, then estimate derivatives using Lemma 1 separately.

\lead{Adding the two branches}The last factor of \eqref{A} is always $P=\diag(q^2,p^2)$. To append the symbol $j$, multiply $A$ on the right by $P^{-1}T_jP$. If the two columns of $A$ are $X,Y$, the respective children have columns
\[
 A_0=[q^2(X+Y),pqY],\qquad A_1=[pqX,p^2(X+Y)] .
\]
Their determinant multipliers are $pq^3,p^3q$. With $U,V$ as in \eqref{kernel}, the ratio of the sum of the two child integrands to the parent integrand is
\[
 u\left(\frac{qU}{qU+V}+\frac{pV}{U+pV}\right)\le u ,
\]
since $qU/(qU+V)\le U/(U+pV)$. Integration and summation over words give $E_{d+1}\le u E_d$, also valid when the next depth is absent. For the derivatives, apply \eqref{der} with $r=1$ to each matrix to obtain
\begin{equation}\label{fib}
 \cost E_d\le\frac{B_d}{4u}E_d,\qquad
 B_d=2d+1+(d-1)^2+2(d-2)^2+2=3d^2-8d+12,\quad d\ge2 .
\end{equation}

\lead{First depth}Here $E_1=J(pq^2,qp^2)=u h(p)$, whence
\begin{equation}\label{one}
 \cost E_1=u\bigl[1+2h(p)-2(q-p)\log(q/p)\bigr]\le (12/5)u .
\end{equation}
\lead{Second depth}When present, each of the two matrices is triangular with diagonal entries $1/s,s$ and remaining nonzero entry $1$ after division by $\sqrt\delta$, where $s=p/q$. By \eqref{det} and \eqref{rect},
\[
 E_2=u^2 F,\qquad F=\int_0^1\int_0^1 f\dd x\dd y,\qquad
 f=\frac{1}{1+x/s+sy},\qquad F\le G(1)\le 8/15 .
\]
We need a sharper derivative estimate than \eqref{fib} at this depth. For $\theta=\log s$, the second $\theta$ derivative of $\log(1/f)$ is the variance of exponents $0,-1,1$, at most their second moment $1-f$. Thus $-\partial_\theta^2\log(u^2f)\le4u+1-f$. Applying the conversion in Lemma 1 and using $4u+(q-p)^2/4\le1$ yields $\cost(u^2f)\le uf(2-f)$. On compact interior bias intervals the derivatives are bounded on the square. Integration and $\int f^2\ge F^2$ now give
\begin{equation}\label{two}
 \cost E_2\le u(2F-F^2)\le(176/225)u .
\end{equation}
Both the size and derivative bounds hold trivially if depth two is absent.

\newpage
\sect{7}{Summing the Fibonacci bounds}
The following geometric sum will majorize finite sums of upper bounds. We never differentiate an infinite series.
\[
 \sum_{d\ge3} B_d\,4^{2-d}
 =\sum_{j\ge1}(3j^2+4j+8)\,4^{-j}=20/3.
\]
\lead{Away from the midpoint}If $p\notin[2/5,3/5]$, then $u\le6/25$. Contraction from depth two gives $E_d\le(8/15)u^d$ for $d\ge3$. By \eqref{fib} and $u\le1/4$ the tail contributes at most $(8/15)(20/3)/16=2/9$. Hence
\[
 \cost C_i\le\left(\frac{12}{5}+\frac{176}{225}\right)\frac6{25}+\frac29
 =\frac{5546}{5625}<\frac{199}{200}.
\]
\lead{Near the midpoint}Let $2/5\le p\le3/5$. We refine the starting value for contraction at depth three, if present. Divide each of its four matrices by $\sqrt\delta$, so the new determinant is one. In this paragraph $b,c,T$ refer to the normalized matrix. The single-switch contributions from \S3 give the following bounds.
\[
\begin{array}{c|c|c}
\text{word}&\text{off-diagonal bound}& W\\ \hline
00,\ 11 & b+c\ge\sqrt{s}+1/\sqrt{s}\ge2 &q^2,\ p^2\\
01 & bc\ge 1/s & u\\
10 & bc\ge s & u
\end{array}
\]
Indeed the two switches for a constant word contribute to one entry. For $01$ they contribute $1/\sqrt{s}$ to opposite entries, and for $10$ they each contribute $\sqrt{s}$.

By \eqref{size} the normalized information of each constant word is at most $7/20$. For either mixed word $bc\ge2/3$, so $T\ge 2\sqrt{1+bc}+2\sqrt{bc}\ge4$. Its information is at most $1/(8bc)$. Since $I$ is homogeneous of degree one, \eqref{det} gives
\[
 E_3\le u^{5/2}\left[(1-2u)\frac7{20}+\frac{u}{8}(s+1/s)\right]
      =\frac{19}{40}u^{5/2}(1-2u).
\]
Use $E_d\le u^{d-3}E_3$ for $d\ge3$. The function $u^{3/2}(1-2u)$ increases to $1/16$ on $[0,1/4]$. Thus \eqref{fib} gives
\[
 \sum_{d\ge3}\cost E_d\le\frac{19}{40}\cdot\frac14\cdot\frac1{16}
            \sum_{d\ge3} B_d\,4^{3-d}=\frac{19}{96}.
\]
Adding \eqref{one} and \eqref{two} yields
\[
 \cost C_i\le\frac35+\frac{44}{225}+\frac{19}{96}
 =\frac{7153}{7200}<\frac{199}{200}.
\]
Together with \eqref{loss} this proves the increment bound for rule A.\fin

\lead{Example}At $p=1/2$ with weights $1,2,3,5,8$, the nonzero competing pairs at the last step, in units of $1/32$, are $(1,2),(1,1),(1,1),(2,1)$. Thus $C_5=[2J(1,2)+2J(1,1)]/32=3\log(3)/16$. This also equals $E_1+E_2$, since \eqref{rect} gives $G(1)=3\log 3-4\log 2$.

\newpage
\sect{8}{Rule B: sums of three or more predecessors}
Now every sum step has $m\ge3$ and $m$ may change from step to step. We will show $\cost C_i\le97/100$. Again only a sum step needs proof. Complementing all bits reflects each $S_i$ about $P_i/2$ and exchanges $p$ with $q$. By \eqref{loss} the whole loss $C_i$ is symmetric, so it suffices to treat $p\le1/2$.

\lead{First depth}Set $k=(m_1+1)/2\ge2$, $v=q-p$ and $x=(k-1)\log(q/p)$. Then
\[
 E_1=J(pq^{m_1},qp^{m_1})=u^k L(x),\qquad
 L(x)=J(e^x,e^{-x})=2\cosh x\log(2\cosh x)-2x\sinh x .
\]
By \eqref{rect} with $z=0$ and the fixed-product calculation following it, $L'(x)\le0$ for $x\ge0$. Differentiation gives $L''=L-2\sech x$. Also $L\ge\sech x$ by applying $\log(1+y)\ge y/(1+y)$ in the two terms of $J$ written as logarithms of ratios.

Since $u'=v$ and $x'=-(k-1)/u$, we have $E_1'=u^{k-1}[kvL-(k-1)L']$ and
\[
 \begin{aligned}
 \cost E_1=u^{k-1}\bigl\{&
 [2ku-k(k-1)v^2-(k-1)^2] L(x)\\
 &+(2k-1)(k-1)vL'(x)+2(k-1)^2\sech x\bigr\}.
 \end{aligned}
\]
The coefficient of $L$ is nonpositive since $2ku\le k/2\le(k-1)^2$. Substituting the lower bound on $L$, dropping the nonpositive derivative term and using $\sech x\le1$ gives
\[
 \cost E_1\le 4^{1-k}\left((k-1)^2+k/2\right)\le1/2 .
\]
The right side before the last inequality equals $1/2$ at $k=2$ and decreases in half-steps. Indeed for $z=k-1\ge1$ and $Q(z)=z^2+(z+1)/2$, we have $2Q(z)-Q(z+1/2)=z^2-z/2\ge0$.

\lead{Every deeper level}For $d\ge2$ we have $R\ge2d$ and $D\le1+3R/2$. In Lemma 1 take $r=2$, permissible since $L_1\ge2$. Using $L_d\ge2$ bounds the numerator in \eqref{der} by
\[
 B(R)=1+3R/2+(R-2)^2+2(R-4)^2+8=3R^2-37R/2+45 .
\]
Since $2\le R_j\le R-2$ for $j<d$ and $s=p/q\le1$, each of the $d-1$ single-switch paths in \S3 contributes at least $\sqrt\delta\,s^{R/2-2}$ to $b+c$. Sum \eqref{size} over the words using \eqref{det}. By Lemma 1 and monotonicity of $G$ we obtain
\[
 \cost E_d\le\frac{B(R)}{4u}E_d\le
 \frac{B(R)}4 u^{R/2}\,G\bigl((d-1)s^{R/2-2}\bigr).
\]
Applying \eqref{G} first at zero and then with $x=s^{R/2-2}$ gives
\begin{equation}\label{long}
 \cost E_d\le\min\left\{\frac{7 B(R)}{20\cdot2^R},\
            \frac{B(R)}4 G(d-1)p^2q^{R-2}\right\}.
\end{equation}
Here $u^{R/2}\le 2^{-R}$ and $u^{R/2}s^{2-R/2}=p^2q^{R-2}$.

\newpage
\sect{9}{Uniform bounds and conclusion}
At an existing depth $d\ge 2$ we need estimates independent of the lengths chosen along the descent. For $4\le R\le8$, the maximum of $p^2q^{R-2}$ occurs at $p=2/R$. Thus the coefficient of $G(d-1)$ in the second bound of \eqref{long} is at most $3/10$, as seen from the five values
\[
\begin{array}{c|ccccc}
 R&4&5&6&7&8\\ \hline
 \displaystyle\frac{B(R)}{R^2}\left(1-\frac2R\right)^{R-2}
 &\dfrac{19}{64}&\dfrac{11}{10}\left(\dfrac35\right)^3
 &\dfrac76\left(\dfrac23\right)^4
 &\dfrac{125}{98}\left(\dfrac57\right)^5
 &\dfrac{89}{64}\left(\dfrac34\right)^6
\end{array}
\]
For $R\ge9$ the first bound in \eqref{long} starts at $1701/20480<21/200$ and decreases, since $2B(R)-B(R+1)=3R^2-49R/2+121/2$ is positive and increasing there. Combining the two ranges with \eqref{G}, depth two costs at most $(3/10)(8/15)=4/25$ and each of depths three and four at most $(3/10)(7/20)=21/200$.

For $d\ge5$, use the first bound at $R=2d$. The resulting majorant starts at $7/128$ and has successive ratios at most $2/5$. Indeed
\[
 8B(R)-5B(R+2)=9R^2-231R/2+260
\]
is positive and increasing for $R\ge10$. The tail is at most $35/384<3/32$. Thus
\[
 \cost C_i\le\frac12+\frac4{25}+2\cdot\frac{21}{200}+\frac3{32}
          =\frac{771}{800}<\frac{97}{100}.
\]
Equation \eqref{loss} gives the increment bound for rule B.

\lead{Conclusion}For either rule, summing the increment estimates gives \eqref{th}. Since $\cost h=1$, we have $(H_n-n\gamma h)''\le0$ on $(0,1)$. Entropies of these finite laws are continuous at both endpoints, so concavity extends to $[0,1]$. Adding the strictly concave function $n\gamma h$ proves strict concavity of $H_n$. Symmetry gives the unique maximum.\fin

The expansion in \S\S2--3 permits steps of both kinds on the same descent. The contraction in \S6 uses a fixed terminal diagonal, while \S8 requires all $L_j\ge2$. Neither estimate proves the unrestricted sign.

\begingroup\small
\lead{Contributions}Joshua Wicoff directed the research. OpenAI GPT Astra generated the mathematical argument, internal checks and manuscript. The proof has not been independently verified by a human.\par\endgroup
\begingroup\footnotesize
\renewcommand{\refname}\endgroup

{\normalsize References}
\begin{thebibliography}{9}\raggedright
\bibitem{N} J. Neunh\"auserer. \emph{Recursive overlap Bernoulli distributions and an entropy concavity conjecture}. \href{https://arxiv.org/abs/2609.05546v2}{arXiv:2609.05546v2}, 22 September 2026. See \S1 and Conjecture 3.1.
\bibitem{MO} J. Neunh\"auserer. \emph{A recursive overlap construction of finite Bernoulli-sum laws and an entropy-concavity conjecture}. \href{https://mathoverflow.net/questions/514729/}{MathOverflow 514729}, 28 August 2026. See also \href{https://mathoverflow.net/a/515134}{Amir's answer} on the weighted formulation and small cases.
\bibitem{HJ} E. Hillion and O. Johnson. \emph{A proof of the Shepp--Olkin entropy concavity conjecture}. \href{https://arxiv.org/abs/1503.01570}{arXiv:1503.01570}, 2015.
\end{thebibliography}
\end{document}